\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Unforced 2D Flows Can Start Bounded and Speed Up Without Limit: Navier--Stokes over Time, Euler Instantly},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Unbounded speed in planar incompressible flows]{Unforced 2D Flows Can Start Bounded and Speed Up Without Limit: Navier--Stokes over Time, Euler Instantly}
\author{Dave Goel}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\norm}[1]{\|#1\|}
\setlist[enumerate,1]{label=(\arabic*)}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25770134}{December 29, 2026, 22:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PLFNB.BPMGS}{mathpreprints.org/PLFNB.BPMGS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We show that planar incompressible flows with bounded initial velocity can reach unbounded speed, for all viscosities as time
goes to infinity, and without viscosity at once. First, for every viscosity $\nu\ge0$ we construct a smooth divergence-free velocity
field of infinite energy on the plane, bounded together with all its derivatives, for which the solution of the unforced Navier--Stokes
equations, or of the Euler equations if $\nu=0$, satisfies $\|u(t)\|_{L^\infty}\ge c\log(2+t)$ for all $t\ge0$. For the
Navier--Stokes equations Gallay proved an upper bound that is linear in time, and knew of no example of unbounded growth. We also show that a bound for the mean
energy on discs of radius $R$ at time $T$ by the supremum of the initial speed can hold only if $R$ is at least of order $T$.
Second, we construct a compactly supported, continuous initial velocity and a weak solution of the Euler equations
with these data and constant energy whose velocity is unbounded at almost every positive time. It is smooth away from one moving
point, and it is the limit in energy of smooth exact solutions whose initial velocities converge uniformly. Both results use exact
solutions of the Euler equations in which compactly supported vortices are nested, each inside the rigidly rotating core of the
next larger one, so that they do not deform each other. At the initial time their velocities nearly cancel, and later they add up.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/PLFNB.BPMGS}{mathpreprints.org/PLFNB.BPMGS} and \href{https://github.com/david44hello/paper_nested_vortices_unbounded_speed/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 22:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25770134}{doi:10.5281/zenodo.25770134} (latest \href{https://doi.org/10.5281/zenodo.25770133}{25770133}) \textperiodcentered{} \href{https://github.com/david44hello/paper_nested_vortices_unbounded_speed/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_nested_vortices_unbounded_speed/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

We consider the unforced incompressible flow equations in the plane,
\begin{equation}\label{ns}
 u_t+(u\cdot\nabla)u=\nu\Delta u-\nabla p,\qquad \dv u=0,\qquad
 x\in\R^2,\ t>0,
\end{equation}
with $\nu>0$ (Navier--Stokes) or $\nu=0$ (Euler), and ask how large the speed can become. Let
$\omega=\partial_1u_2-\partial_2u_1$ be the vorticity, and let $u_0$ and $\omega_0$ be the initial
velocity and vorticity. For smooth solutions with finite energy neither the energy nor the maximum of
$|\omega|$ increases, and the speed is controlled by these two quantities,
since $\norm{u}_\infty\le C\norm{u}_2^{1/2}\norm{\omega}_\infty^{1/2}$. So a smooth planar flow with finite
energy and bounded vorticity has bounded speed for all time. We show what can happen without one of the two
conditions. With infinite energy the maximum of the speed can grow without bound as $t\to\infty$, with or
without viscosity (Theorem~\ref{main}). Without a bound on the vorticity a continuous velocity of
finite energy can become unbounded at once in the Euler equations (Theorem~\ref{cont}). Both results come from one
exact construction with nested vortices.

\subsection{Growth of the speed for all time}
In this subsection the velocity is bounded and need not decay at infinity. The pressure is always the canonical one,
$p=\sum R_iR_j(u_iu_j)$ with $R_i$ the Riesz transforms. It lies in BMO and is
determined up to a function of time. This excludes a uniform pressure gradient, for example $u=c(t)$ and $p=-c'(t)\cdot x$,
where the speed can grow for a trivial reason. For $\nu>0$ the data are divergence free,
bounded and uniformly continuous, and $u$ is the unique global mild solution, which is
continuous in time with values in the space of such fields
\cite{GMS}, \cite[Theorem 1.1]{Ga}. For $\nu=0$ we consider solutions in the sense of
distributions whose velocity and vorticity are bounded on bounded time intervals and which
attain the initial velocity in $L^1_{\rm loc}$. Global existence in this
class goes back to Serfati \cite{S}, see \cite[p.~6]{Ga}. For the solutions below
existence is explicit, and uniqueness follows from Lemma~\ref{unique}.

When $\omega_0$ is bounded as well,
\begin{equation}\label{upper}
 \norm{u(t)}_\infty\le C\norm{u_0}_\infty(1+\norm{\omega_0}_\infty t)
\end{equation}
with a universal constant $C$. For $\nu>0$ this is a theorem of Gallay \cite[Theorem 1.2]{Ga}. It rests on
the local energy estimates of Zelik \cite{Z}. Gallay remarks that the bound extends to $\nu=0$
\cite[p.~6]{Ga}. On the linear dependence on time the same paper says
\cite[p.~7]{Ga}: ``to the author's knowledge there is no example of a solution to the
Navier--Stokes equations (1.1) for which the $L^\infty$ norm of the velocity field
grows unboundedly in time.'' We give one.

\begin{theorem}\label{main}
Let $\nu\ge0$. There are $c>0$ and a divergence free field $u_0$ on $\R^2$,
bounded together with all its derivatives, such that the solution of \eqref{ns}
satisfies $\norm{u(t)}_\infty\ge c\log(2+t)$ for all $t\ge0$.
\end{theorem}

The optimal rate between $\log t$ and the linear bound \eqref{upper} is open.

\begin{corollary}\label{inflation}
For every $\eps>0$ there is a divergence free $u_0\in C_c^\infty(\R^2)$ with
$\norm{u_0}_\infty\le\eps$ whose Euler solution satisfies
$\norm{u(t)}_\infty\ge\eps^{-1}$ for some $t\in(0,\eps)$.
\end{corollary}

By Theorem~\ref{main} neither equation admits a bound for $\norm{u(t)}_\infty$ by a function of
$\norm{u_0}_\infty$ that holds for all time. The Euler solutions $u^J$ in
\eqref{uJ} below have compact support, so they also exist on periodic boxes. There a
bound that is uniform in time, for data with $\norm{u_0}_\infty$ and
$\norm{\omega_0}_\infty$ below fixed constants, must grow at least like the logarithm
of the period.

By Corollary~\ref{inflation} the Euler equations in the plane are strongly ill-posed in
the space of divergence-free velocities in $C_0(\R^2)$, the continuous fields vanishing at
infinity, in the sense of Elgindi and Masmoudi \cite[Definition 1.1]{EM}. The divergence-free fields in $H^3(\R^2)$ serve
as the smaller space in which solutions exist and are unique. For derivatives of the velocity such results are
known, see Section~\ref{ssloss}.

\paragraph{Energy in discs.} The bound \eqref{upper} rests on an estimate for the mean
energy on large discs,
\begin{equation}\label{ul}
 \sup_x\frac1{\pi R^2}\int_{B(x,R)}|u(y,T)|^2\,dy\le K\norm{u_0}_\infty^2 ,
\end{equation}
with a universal $K$. Here and below $B(x,R)$ is the closed disc with centre $x$ and radius $R$.
Put $U=\norm{u_0}_\infty$ and $W=\norm{\omega_0}_\infty>0$. For
$\nu>0$ Gallay proves \eqref{ul}, for all times up to $T$, if
$R\ge C\max\{U/W,(\nu T)^{1/2},UWT^2\}$ \cite[(1.15) and Proposition 3.8]{Ga}. The same paper notes
that the growth of $R$ like $T^2$ may not be optimal \cite[p.~6]{Ga}, and it describes a
bound for the energy in a fixed region by the initial energy density alone as the
original question \cite[p.~7]{Ga}.

\begin{theorem}\label{ulthm}
For every $K\ge1$ there is $c>0$ such that for every $\nu\ge0$ there is $T_0(K,\nu)$ with
the following property. For every $T\ge T_0(K,\nu)$ there is a divergence free
$u_0\in C_c^\infty(\R^2)$ with $\frac38\le\norm{u_0}_\infty\le1$, and with derivatives
bounded independently of $T$, such that the solution $u$ of \eqref{ns} with viscosity $\nu$ and initial velocity $u_0$ violates
\eqref{ul} for every $0<R\le cT$. For $\nu=0$ one
can choose $u_0$ with $\norm{\omega_0}_\infty\ge\frac1{200}$ in addition.
\end{theorem}

So a bound \eqref{ul} for all data requires that $R$ grows at least linearly in $T$. We can also have
$\norm{u_0}_\infty=1$ in Theorem~\ref{ulthm}. Let $a=1/\norm{u_0}_\infty\in[1,\frac83]$. For $\nu=0$ use
$a\,u(x/a,t)$, which keeps the time and the maximum of the vorticity and enlarges the discs. For $\nu>0$ use
$a\,u(ax,a^2t)$. The normalized example at time $T$ then comes from the example built for the time $a^2T$.
Here $\norm{u_0}_\infty$ does not depend on $T$ in our proof, so all large times are reached. Hence on discs of fixed radius there is no bound in terms of
$\norm{u_0}_\infty$ alone that holds for all time. For $\nu>0$ the initial vorticity of our examples tends to zero as
$T\to\infty$.

\subsection{Instantaneous loss of continuity}\label{ssloss}
In this subsection $\nu=0$ and the energy is finite.
A weak solution of the Euler equations with data $u_0\in L^2$ is a divergence-free $u\in C([0,\infty);L^2)$ with
$u(0)=u_0$ and
\[
 \int_0^\infty\!\!\int_{\R^2}\big(u\cdot\partial_t\psi+(u\otimes u):\nabla\psi\big)\,dx\,dt
 +\int_{\R^2}u_0\cdot\psi(x,0)\,dx=0
\]
for all divergence-free $\psi\in C_c^\infty(\R^2\times[0,\infty);\R^2)$.

\begin{theorem}\label{cont}
There are a continuous, compactly supported, divergence-free field $u_0$ on $\R^2$ and a
weak solution $u\in C([0,\infty);L^2(\R^2))$ of the Euler equations with $u(0)=u_0$ and the
following properties.
\begin{enumerate}
\item There is a continuous curve $Y_\infty(t)$ in $\R^2$ such that $u$ is smooth on
$\{(x,t):x\ne Y_\infty(t)\}$. The energy $\frac12\norm{u(t)}_2^2$ is constant, and the
vorticity is bounded in $L^q$, uniformly in time, for every $1\le q<2$.
\item For almost every $t>0$ the velocity $u(t)$ is essentially unbounded in every
neighbourhood of $Y_\infty(t)$.
\item There are smooth solutions $v^J$, $J\ge1$, of the Euler equations, supported in a fixed ball for all
times, with $v^J(0)\to u_0$ uniformly and $\sup_{t\ge0}\norm{v^J(t)-u(t)}_2\to0$ as $J\to\infty$.
\end{enumerate}
\end{theorem}

The solution has compact support because the vortices are nested. Since its vorticity lies in $L^q$ for
$1\le q<2$, the velocity $u(t)$ lies in $L^r$ for $1\le r<\infty$. So the canonical pressure $p(t)$,
which is determined up to a function of time, can be chosen in $L^r$ for $1<r<\infty$.

\paragraph{Smooth solutions.} The proof shows that $\norm{v^J(t)}_\infty\to\infty$ as $J\to\infty$ for
almost every $t>0$, while the data $v^J(0)$ converge uniformly.
For derivatives of the velocity such losses are known. Bourgain and Li
\cite[Theorem 1.5]{BL} construct compactly supported planar data in $C^k$, for every integer
$k\ge1$, with $\operatorname{ess\,sup}_{0<t\le t_0}\norm{D^ku(t)}_\infty=\infty$ for every
$t_0>0$, while the derivatives of order $k-1$ stay continuous. See also Elgindi and Masmoudi \cite[Theorems 1.5
and 7.1]{EM}. In three dimensions Guo, Xiong and Zhao \cite[Theorem 1.1]{GXZ} recently proved
inflation of the $L^p$ norm of the velocity along smooth solutions for $1<p<\infty$, $p\ne2$. For $1<p<2$ their flows also start from velocities that nearly cancel,
those of two vortex rings of opposite circulation, which move apart later. Here the maximum of the velocity itself is lost, in the plane.

\paragraph{Weak solutions.} Without a condition on the energy, bounded or continuous data say
little about later times. For example, let $G$ be an open disc. Proposition 3.3 of De Lellis and
Sz\'ekelyhidi \cite{DS}, applied with the zero subsolution and the energy density
$\frac12|v(x,t)|^2=t(2-t)1_G(x)$ for $0<t<2$, gives weak solutions that start from zero and whose
speed jumps across $\partial G$ at all these times. The proposition gives weak continuity in time.
Since the energy is continuous, the solutions lie in $C([0,2];L^2)$, vanish at $t=2$ and can be
extended by zero. Their energy increases for $0<t<1$. The solution in Theorem~\ref{cont} has constant
energy and is a limit of smooth solutions with uniformly convergent data. We make no uniqueness
assertion for the data $u_0$. The theorem concerns the solution obtained from the explicit
approximation in part (3).

\paragraph{Viscosity.} Theorem~\ref{cont} has no counterpart for the unforced planar Navier--Stokes
equations with a fixed viscosity. Their mild solution with bounded and uniformly continuous data is
bounded on bounded time intervals, by a constant that depends only on the viscosity, the interval
and the initial maximum. See Giga, Matsui and Sawada \cite{GMS} and Gallay \cite[Theorem 1.1 and
(1.11)]{Ga}.

\subsection{Related constructions}
Crouseilles and Faou \cite{CF} found explicit
quasi-periodic solutions of the Euler equations on the two-dimensional torus. Radial
vortices with compactly supported velocity are carried by a shear flow, along strips
where its velocity is constant. Enciso, Peralta-Salas and Torres de Lizaur \cite{EPT}
extended the construction to dimension three and all even dimensions. In dimension two
they also showed that the initial stream functions of such solutions are dense in $L^q$
for $1\le q<\infty$, and weak-$*$ dense in $L^\infty$. This paper builds on the idea of compactly supported vortices
on a steady background. Here the carrier is a flow in
locally rigid rotation. This allows the construction to be repeated inside each vortex,
on arbitrarily many scales, and the velocities of all scales to be added at one point.

Page and theorem numbers of cited papers refer to the arXiv versions, where the references list one.

\section{Idea of the proofs}

\paragraph{Nesting.} Let $W=\nabla^\perp\phi$ be a planar flow that solves the Euler equations and is supported in a small disc,
where $x^\perp=(-x_2,x_1)$ and $\nabla^\perp\phi=(-\partial_2\phi,\partial_1\phi)$.
In a frame that rotates with constant angular speed $A$ the flow feels an additional force, a multiple of
$AW^\perp$. Since $W^\perp=-\nabla\phi$, this force is a gradient and changes only the pressure. So the small flow can be placed
in the rigidly rotating core of a larger vortex, and neither of them deforms the other (Lemma~\ref{nest}). The small flow
may itself consist of nested vortices, so the step can be repeated. This gives exact Euler
solutions with $J$ vortices whose radii form a geometric progression. The centre of each vortex moves on a circle around the
centre of the next larger one, and the angular speeds add up. At a point in all the cores the velocity is, up to a bounded error, a sum
\[
 \sum_{j}b_j\,e(\theta_j(t))^\perp,\qquad e(\theta)=(\cos\theta,\sin\theta),\qquad\theta_j(t)=j\pi+\Omega_jt,
\]
with one vector for each scale. At $t=0$ the directions alternate and the vectors nearly cancel. Later the phases have changed, and
the vectors add up.

\paragraph{Scales going to infinity.} We take the radii $9^j$, $1\le j\le J$, and speeds of order one. Then $b_j$ is of order one and
$\Omega_j$ of order $9^{-j}$. At the time $T_J=\pi9^J$ each quotient
$T_J/9^j$ is an odd multiple of $\pi$. The angle $\Omega_jT_J$ is a sum of $J-j+1$ such multiples, so all phases $\theta_j$ agree modulo $2\pi$. The speed is then at least $J$, which is of order $\log T_J$, while the initial speed is below
$4$ for all $J$. Rescaled copies of these flows, placed far from each other, form one flow whose
speed is large at every large time. For Navier--Stokes with a very small viscosity the vortices only acquire Gaussian tails up to the time $T_J$.
The resulting error is so small that it stays small in spite of the exponential growth of perturbations. A
scaling then reaches every viscosity, and a weighted estimate shows that distant copies hardly influence each other. At the time $T_J$ the speed is
large on a whole disc with radius of order $T_J$, and this gives Theorem~\ref{ulthm}.

\paragraph{Scales going to zero.} We take the radii $9^{-m}$, $m\ge1$, and speeds of order $m^{-1/2}$. The angular speeds then grow geometrically.
At $t=0$ the sum is a convergent alternating series, and the velocity is continuous. For $t>0$ it is a lacunary trigonometric series whose
coefficients are not square summable, and its partial sums are unbounded for almost every $t$. The velocity follows these partial sums on
discs that shrink to one moving point.

\section{Nested vortices}\label{secnest}

For $x=(x_1,x_2)$ let $x^\perp=(-x_2,x_1)$, let
$\nabla^\perp\phi=(-\partial_2\phi,\partial_1\phi)$, and let $R_\theta$ be the rotation
by the angle $\theta$. Write $e(\theta)=(\cos\theta,\sin\theta)$. Discs $B(a,r)$ are closed.

\begin{lemma}\label{nest}
Let $W=\nabla^\perp\phi$ be a smooth Euler solution with pressure $q$, and let $W$, $\phi$
and $q$ be supported in $B(0,r)$ for all times. Let $U(x)=f(|x|)x^\perp$ be smooth, with
support in $B(0,r_1)$ and $U(x)=A x^\perp$ for $|x|\le\varrho$, where $A\ne0$. Let
$a\in\R^2$ with $|a|+r\le\varrho$, and put $z=R_{-A t}x-a$. Then
\[
 u(x,t)=U(x)+R_{A t}W(z,t)
\]
is a smooth Euler solution with pressure
\[
 p(x,t)=-\int_{|x|}^\infty sf(s)^2\,ds+q(z,t)+2A\,\phi(z,t),
\]
and $u$, $p$ and a stream function of $u$ are supported in $B(0,r_1)$.
\end{lemma}
\begin{proof}
Let $\widehat W(x,t)=R_{A t}W(z,t)$. It is supported in $B(0,\varrho)$, where
$U=A x^\perp$. As $\frac{d}{d\theta}R_\theta w=(R_\theta w)^\perp$,
\[
 \partial_t\widehat W=A\widehat W^\perp-(U\cdot\nabla)\widehat W
   +R_{A t}(\partial_tW)(z,t),\qquad
 (\widehat W\cdot\nabla)U=A\widehat W^\perp .
\]
Hence $\partial_t\widehat W+(U\cdot\nabla)\widehat W+(\widehat W\cdot\nabla)U
+(\widehat W\cdot\nabla)\widehat W=2A\widehat W^\perp-\nabla_x[q(z,t)]$. Since
$W^\perp=-\nabla\phi$, the first term is $-2A\nabla_x[\phi(z,t)]$. Also
$(U\cdot\nabla)U=-f(|x|)^2x$. This gives the formula for $p$. A stream function is
$-\int_{|x|}^\infty sf(s)\,ds+\phi(z,t)$. The pressure has compact support and solves
$-\Delta p=\dv\dv(u\otimes u)$, so it is the canonical one.
\end{proof}

\section{Scales going to infinity: the Euler equations}\label{seceuler}

\begin{lemma}\label{unique}
Let $u$ and $v$ be Euler solutions on $[0,S]$ with the same data, with bounded velocity
and vorticity, and let $\nabla u$ be bounded. Then $u=v$.
\end{lemma}
\begin{proof}
Let $d=v-u$ and $D(t)^2=\sup_z\int_{B(z,1)}|d(x,t)|^2dx$. Then
$d_t+(v\cdot\nabla)d+(d\cdot\nabla)u=-\nabla q$ with
$q=\sum R_iR_j(v_iv_j-u_iu_j)$. The argument of $R_iR_j$ is at most $C|d|$. Split it into
the part in $B(z,4)$ and the rest. The first part contributes at most $CD$ to $q$ in
$L^2$. The kernel of $R_iR_j$ has a gradient of size $|x|^{-3}$. So, after subtraction of its value at $z$,
which depends on $z$ and $t$ only, the second part is at most
$C\int_{|y-z|\ge4}|y-z|^{-3}|d(y)|\,dy$ on $B(z,2)$. The ring $2^k\le|y-z|<2^{k+1}$ is covered by $C4^k$ discs of
radius one, so this is at most $C\sum_{k\ge2}2^{-3k}4^kD\le CD$. So $\inf_b\norm{q-b}_{L^2(B(z,2))}\le CD$. Multiply the
equation by $\varphi^2d$, where $\varphi$ is a cutoff function, equal to one on $B(z,1)$ and
supported in $B(z,2)$. This is justified, because the first derivatives of $v$ in $x$ and $t$
are bounded in $L^s$ on discs of radius one for $1<s<\infty$, uniformly in time. For
$\nabla v$ this follows from the bounds on $v$ and its vorticity. For the pressure split
$v\otimes v$ by a smooth cutoff. The near part has a gradient in $L^s$, which the Riesz
transforms preserve, and the kernel of the far part has an integrable gradient. The equation
then gives $v_t$. We obtain $\frac{d}{dt}\int\varphi^2|d|^2\le CD^2$ with $C$ independent of
$z$. We integrate this in time first and then take the supremum over $z$. Hence $D(t)^2\le C\int_0^tD^2$ and $D=0$.
\end{proof}

\paragraph{The hierarchy.} Fix $g\in C_c^\infty([0,\infty))$ with $0\le g\le1$,
$g=1$ on $[0,\frac32]$ and $g=0$ on $[2,\infty)$. For $j\ge1$ let
\[
 \ell_j=9^j,\qquad V_j(y)=\ell_j^{-1}g(|y|/\ell_j)\,y^\perp .
\]
Then $|V_j|\le2$, $V_j$ is supported in $B(0,2\ell_j)$, and $V_j(y)=\ell_j^{-1}y^\perp$
for $|y|\le\frac32\ell_j$. Given $J\ge1$
let
\begin{equation}\label{X}
 X_J=0,\qquad X_{j-1}=X_j+\ell_je(\theta_j),\qquad
 \theta_j(t)=j\pi+\Omega_jt,\qquad \Omega_j=\sum_{i=j}^J\ell_i^{-1},
\end{equation}
for $1\le j\le J$, and
\begin{equation}\label{uJ}
 u^J(x,t)=\sum_{j=1}^JV_j\big(x-X_j(t)\big).
\end{equation}

\begin{proposition}\label{euler}
\begin{enumerate}
\item $u^J$ is a smooth Euler solution, and $u^J$ and its pressure are supported in
$B(0,2\ell_J)$ for all $t$. Moreover $|\nabla^mu^J|\le C_m$ for $m\ge1$, with $C_m$
independent of $J$ and $t$.
\item For $t\ge0$,
\begin{equation}\label{finite}
 \norm{u^J(t)}_\infty\le\frac{27}8+\frac98\sum_{i=1}^J\min\{2,\Omega_it\}.
\end{equation}
So $\norm{u^J(0)}_\infty<4$, and $\norm{u^J(t)}_\infty\le C\log(2+t)$ with $C$ independent
of $J$.
\item At $T_J=\pi9^J$ one has $|u^J(X_0(T_J),T_J)|\ge J$. If $|t-T_J|\le1$ then
$|u^J(X_0(t),t)|\ge\frac12J$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For $2\le j\le J$ the disc $B(X_{j-1},2\ell_{j-1})$ lies in
$B(X_j,\ell_j+\frac29\ell_j)$, hence in the rigid core $B(X_j,\frac32\ell_j)$ of level $j$. Apply Lemma~\ref{nest} from the
smallest level outwards. The field $V_1$ is a steady solution. If the levels below
$j$, centred at $X_{j-1}$, form a solution, then adding $V_j$ with
$A=\ell_j^{-1}$ and the shift $a=\ell_je(j\pi)$ gives a solution, in which all angles of levels $i\le j$ gain
the rate $\ell_j^{-1}$. This is \eqref{X}. The derivative bounds
follow from $|\nabla^mV_j|\le C_m\ell_j^{-m}$.

(2) Outside $B(0,2\ell_J)$ the field vanishes. Otherwise let $k$ be the smallest level
with $x\in B(X_k(t),2\ell_k)$. The levels below $k$ vanish at $x$. For $j>k$ the point $x$
lies in the rigid core of level $j$ and
\[
 V_j(x-X_j)=\sum_{i=k+1}^j9^{i-j}e(\theta_i)^\perp+\ell_j^{-1}(x-X_k)^\perp .
\]
The last term is at most $2\cdot9^{k-j}$, with sum over $j>k$ at most $\frac14$. The
double sum over $j>k$ equals
\begin{equation}\label{ci}
 \sum_{i=k+1}^Jc_i\,e(\theta_i(t))^\perp,\qquad
 1\le c_i=\sum_{j=i}^J9^{i-j}\le\tfrac98 .
\end{equation}
At $t=0$ we have $e(\theta_i)=(-1)^ie(0)$. As $c_i$ is monotone in $i$ and the signs
alternate, the size of \eqref{ci} is then at most $\frac98$. This holds for every $k$, and
$k$ may depend on $x$ and $t$. At time $t$ each unit vector
has moved by at most $\min\{2,\Omega_it\}$. With $|V_k|\le2$ and
$2+\frac98+\frac14=\frac{27}8$ this proves \eqref{finite}. Since
$\Omega_i\le\frac98\,9^{-i}$, the terms with $9^i\le t$ give at most $C\log(2+t)$, and the
others are bounded by a geometric series.

(3) For each $j$ the number $T_J/\ell_j=\pi9^{J-j}$ is an odd multiple of $\pi$.
So $\Omega_jT_J$ is a sum of $J-j+1$ odd multiples of $\pi$, and
$\theta_j(T_J)\equiv(J+1)\pi$ modulo $2\pi$ for every $j$. By \eqref{X},
$|X_0-X_j|\le\sum_{i\le j}\ell_i\le\frac98\ell_j$. So $X_0$ lies in all the rigid cores and
\begin{equation}\label{center}
 u^J(X_0,t)=\sum_{j=1}^J\sum_{i=1}^j9^{i-j}e(\theta_i(t))^\perp .
\end{equation}
At $t=T_J$ all unit vectors agree and the sum is at least $J$. For $|t-T_J|\le1$
the angles change by at most $\Omega_1\le\frac18$, and $\cos\frac18>\frac12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $\nu=0$]
If $u$ solves the Euler equations so does $u(x/\lambda,t/\lambda)$. For
$1\le\lambda\le9$ the rescaled $u^J$ is at least $\frac12J$ somewhere at every time in
$[\lambda T_J,\lambda T_J+1]$. The finitely many values $\lambda=1+i/T_J$ with integers
$0\le i\le8T_J$ make these intervals cover $[T_J,T_{J+1}]$, because $T_{J+1}=9T_J$. Do this for all $J\ge1$, add the steady solution $V_1$ to the list,
and call the solutions $u_1,u_2,\ldots$ and their pressures $p_1,p_2,\ldots$. Let $u_k$
and $p_k$ be supported in $B(0,\varrho_k)$. Choose centres $a_k$ on a ray such that the
discs $B(a_k,\varrho_k)$ are disjoint and every bounded set meets only finitely many of
them, and put
\[
 u(x,t)=\sum_ku_k(x-a_k,t),\qquad p(x,t)=\sum_kp_k(x-a_k,t).
\]
These sums are locally finite, so $u$ is smooth and solves \eqref{ns} with pressure $p$.
By Proposition~\ref{euler}, $\norm{u(0)}_\infty\le4$, all derivatives of $u$ in $x$ are
bounded, and
\begin{equation}\label{logup}
 \norm{u(t)}_\infty\le C\log(2+t).
\end{equation}

The pressure is the canonical one. Indeed the partial sums $u^{(N)}$ and $p^{(N)}$
have compact support, so $p^{(N)}$ is the canonical pressure of $u^{(N)}$, and
$\norm{p^{(N)}(t)}_{\rm BMO}\le C\norm{u^{(N)}(t)}_\infty^2$ is bounded in $N$ by
\eqref{logup}. On each disc $p^{(N)}=p$ for large $N$, hence $p(t)\in{\rm BMO}$. In BMO the
solution of $-\Delta p=\dv\dv(u\otimes u)$ is unique up to a constant
\cite[Lemma 2.2]{Ga}. By Lemma~\ref{unique}, $u$ is the only solution with these data.

For $t\in[T_J,T_{J+1}]$ we have $\norm{u(t)}_\infty\ge\frac12J\ge c\log(2+t)$, and for
$0\le t\le T_1$ we have $\norm{u(t)}_\infty\ge\norm{V_1}_\infty\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{inflation}]
Use $\kappa u^J(\mu x,\kappa\mu t)$ with $4\kappa=\eps$, then an integer $J\ge\max\{1,4\eps^{-2}\}$, then
$\mu$ so large that $T_J<\eps\kappa\mu$.
\end{proof}

\section{Scales going to infinity: positive viscosity}\label{secvisc}

\begin{proposition}\label{visc}
There is $\delta>0$ such that for all large $J$ and all
$0<\nu\le\delta T_J^{-2}$ the Navier--Stokes solution $u^{J,\nu}$ with data
$u^J(0)$ satisfies $|u^{J,\nu}(X_0(t),t)|\ge\frac13J$ for $T_J\le t\le T_J+1$.
\end{proposition}
\begin{proof}
Since $u^J(0)$ is smooth with compact support, the mild solution $u^{J,\nu}$ is also the solution of finite energy.
Let $T=T_J+1$, so $\nu T\le1$ for large $J$. Let $V_j^\nu(\cdot,t)=e^{\nu t\Delta}V_j$.
It has the form $f_j(|y|,t)y^\perp$. Put
$u^a=\sum_jV_j^\nu(x-X_j(t),t)$ with the same centres \eqref{X}.

\emph{Residual.} Let $E_j=V_j^\nu-\ell_j^{-1}y^\perp$, a smooth field on $\R^2$. The
rotation $\ell_j^{-1}y^\perp$ is harmonic, so the heat kernel gives for $0\le t\le T$
\begin{equation}\label{tails}
\begin{aligned}
 |E_j|+|\nabla E_j|&\le Ce^{-c\ell_j^2/(\nu T)}&&(|y|\le\tfrac75\ell_j),\\
 |V_j^\nu|+|\nabla V_j^\nu|&\le Ce^{-c|y|^2/(\nu T)}&&(|y|\ge\tfrac{11}5\ell_j).
\end{aligned}
\end{equation}
Here $c$ and $C$ do not depend on $j$, $J$ or $\nu$.
By \eqref{X}, $X_i'=\sum_{j>i}\ell_j^{-1}(X_i-X_j)^\perp$. Since $V_i^\nu$ is of the
form $f(|y|,t)y^\perp$, we have $(y^\perp\cdot\nabla)V_i^\nu=(V_i^\nu)^\perp$. So the
rigid rotations of the levels $j>i$ and the motion of the centre $X_i$ contribute
$2\sum_{j>i}\ell_j^{-1}(V_i^\nu)^\perp$, a gradient on the whole plane. The
self-interactions are gradients as well. So $u^a$ solves \eqref{ns} up to a gradient
and the error
\[
 \mathcal R=\sum_{i<j}\big[(E_j\cdot\nabla)V_i^\nu+(V_i^\nu\cdot\nabla)E_j\big],
\]
with $E_j$ evaluated at $x-X_j$ and $V_i^\nu$ at $x-X_i$. If
$|x-X_j|\le\frac75\ell_j$ the first line of \eqref{tails} applies to $E_j$. If
$|x-X_j|\ge\frac75\ell_j$ then for $i<j$ we have
$|X_i-X_j|\le\frac98\ell_j$, so
$|x-X_i|\ge\frac{11}{40}\ell_j\ge\frac{11}5\ell_i$, and the second line applies to
$V_i^\nu$, while $|E_j|+|\nabla E_j|\le C(1+|x-X_i|)$. So the $L^2$ norm of each term with
$i<j$ is at most $C\ell_je^{-c\ell_j^2/(\nu T)}$, with a smaller $c$. As $\ell_j\ge1$ and
$J$, $\ell_J\le CT$, summation gives $\norm{\mathcal R}_2\le CT^Ce^{-c/(\nu T)}$.

\emph{Error.} Let $w=u^{J,\nu}-u^a$. Then $w(0)=0$ and
$\frac{d}{dt}\norm w_2\le\norm{\nabla u^a}_\infty\norm w_2+\norm{\mathcal R}_2$ almost
everywhere, with $\norm{\nabla u^a}_\infty\le\sum_jC\ell_j^{-1}\le C_0$. As
$\nu T\le2\delta/T$ for large $J$,
\[
 \norm{w(t)}_2\le CT^Ce^{C_0T-cT/(2\delta)}\le e^{-T}
\]
if $\delta$ is so small that $c/(2\delta)>C_0+2$ and $J$ is large. The vorticities of $u^{J,\nu}$ and $u^a$ are
bounded in $L^4$ by $\sum_j\norm{\curl V_j}_4\le C\sum_j\ell_j^{-1/2}\le C$, because neither
the vorticity equation nor the heat equation increases this norm. So
$\norm{\nabla w}_4\le C$ and
\begin{equation}\label{close}
 \norm w_\infty\le C\norm w_2^{1/3}\norm{\nabla w}_4^{2/3}\le Ce^{-T/3} .
\end{equation}
Finally $|X_0-X_j|\le\frac98\ell_j<\frac75\ell_j$, so by \eqref{tails} the value
$u^a(X_0,t)$ differs from \eqref{center} by an exponentially small amount.
\end{proof}

\begin{lemma}\label{local}
Let $\nu=1$, and let $u,v$ be mild solutions of \eqref{ns} whose data are divergence free,
uniformly continuous, bounded by $4$, and coincide on $B(a,R')$. Then
$|u-v|\le C(T)(1+R)^{1/2}(1+R')^{-1/2}$ on $B(a,R)\times[0,T]$, where $C(T)$ depends only
on $T$.
\end{lemma}
\begin{proof}
On $[0,T]$ both solutions are bounded by a constant $M(T)$, for instance by
\cite[(1.13)]{Ga}. Let $d=u-v$ and $m(t)=\sup_x(1+|x-a|)^{-1/2}|d(x,t)|$. The kernel of
$e^{t\Delta}\mathbb P\dv$ is bounded by $C(|z|+\sqrt t)^{-3}$. Moreover
$(1+|y-a|)^{1/2}\le(1+|x-a|)^{1/2}(1+|x-y|)^{1/2}$ and
$\int(|z|+\sqrt t)^{-3}(1+|z|^{1/2})\,dz\le C(t^{-1/2}+t^{-1/4})$. So
\[
 m(t)\le C(T)\Big(m(0)+M(T)\int_0^t(t-s)^{-1/2}m(s)\,ds\Big).
\]
Insert this inequality into itself once. Since
$\int_s^t(t-r)^{-1/2}(r-s)^{-1/2}dr=\pi$, the new kernel is bounded, and Gronwall's
inequality gives $m(t)\le C(T)m(0)\le8C(T)(1+R')^{-1/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $\nu>0$]
If $v$ solves \eqref{ns} with viscosity one, then $\sqrt\nu\,v(x/\sqrt\nu,t)$ solves it with
viscosity $\nu$. So let $\nu=1$. If $0<\kappa\le\delta T_J^{-2}$, the field
$u^{J,\kappa}(\kappa x,\kappa t)$ solves \eqref{ns} with viscosity one. Its data are
below $4$, with derivatives bounded uniformly in $J$ and $\kappa$, and have compact
support. Somewhere it is at least $\frac13J$ at each time of
$[T_J/\kappa,(T_J+1)/\kappa]$. Let $s_J=\delta^{-1}T_J^3$. For
$s\in[s_J,s_{J+1}]$ the choice $\kappa=T_J/s$ is admissible, and the interval
starts at $s$ and has length $s/T_J$. Fix $J_0\ge4$ such that Proposition~\ref{visc} applies to all
$J\ge J_0$. These lengths are at least $s_J/T_J>0$. So for each $J\ge J_0$ finitely many of these
solutions cover the compact interval $[s_J,s_{J+1}]$. Enumerate all of them as $u_1,u_2,\ldots$, with
data supported in $B(0,\varrho_k)$ and intervals $I_k$. They cover $[s_*,\infty)$ with $s_*=s_{J_0}$. Include one more solution in the list, with data
$V(x)=\varrho^{-1}g(|x|/\varrho)x^\perp$. This is a rotationally symmetric swirl, so it
evolves by the heat equation. On the circle $|x|=\varrho$ its speed is one at $s=0$, and
$\norm{e^{s\Delta}V-V}_\infty\le Cs^{1/2}\norm{\nabla V}_\infty\le Cs_*^{1/2}/\varrho$ for
$0\le s\le s_*$. So for $\varrho$ large the speed stays above $\frac12$ on this circle.

By Lemma~\ref{local} there are radii $R_k'\ge\varrho_k$, each depending only on $u_k$ and
$I_k$, with the following property. Let $u$ be a solution with data bounded by $4$ that
agree with those of $u_k(\cdot-a_k,\cdot)$ on $B(a_k,R_k')$. Then the two solutions differ
by at most one at the points where $u_k$ is known to be large, for all times in $I_k$,
because these points stay in a bounded set. For $V$ we ask for a difference of at most
$\frac14$ on the circle $|x-a_k|=\varrho$, for all times in $[0,s_*]$. Choose the centres $a_k$ on a ray, one after the
other, with $|a_k-a_l|>R_k'+R_l'+1$ for $k\ne l$, and let $u_0=\sum_ku_k(x-a_k,0)$. This
field is bounded by $4$, its derivatives are bounded, and the property applies to its
solution $u$ for every $k$. For $J\ge J_0$ and $s\in[s_J,s_{J+1}]$ we get
$\norm{u(s)}_\infty\ge\frac13J-1\ge\frac1{12}J\ge c\log(2+s)$ with some $c>0$, and
$\norm{u(s)}_\infty\ge\frac14$ for $s\in[0,s_*]$. So the bound holds for all
times with a smaller $c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ulthm}]
Fix an integer $d>\frac{13}4+4\sqrt K$, let $J>d$ and $m=J-d$. Let
$x\in B(X_m,2\ell_m)$ at time $T_J$, and let $k\le m$ be the smallest level with
$x\in B(X_k,2\ell_k)$. All vectors in \eqref{ci} now agree, so
\begin{equation}\label{disc}
 |u^J(x,T_J)|\ge(J-k)-2-\tfrac14\ge d-\tfrac94 .
\end{equation}
If $R\le\frac12\ell_m$ then $B(X_0,R)\subset B(X_m,2\ell_m)$, because
$|X_0-X_m|\le\frac98\ell_m$. Moreover $u^J(0)=V_J$ on the circle $|x|=\frac32\ell_J$, so
$\frac32\le\norm{u^J(0)}_\infty\le4$. We show that $c=9^{-d}/(8\pi)$ is suitable.

\emph{Euler.} Let $T\ge4T_{d+1}$. Choose $J>d$ with $4T_J\le T<4T_{J+1}$ and put
$\lambda=T/(4T_J)\in[1,9)$. The field $\frac14u^J(x/\lambda,t/(4\lambda))$ is an Euler
solution. By \eqref{disc}, at time $T$ its mean energy on
the disc of radius $R$ about $\lambda X_0(T_J)$ is at least $\frac1{16}(d-\frac94)^2>K$
if $R\le\frac12\lambda\ell_m$. As $\ell_m=9^{-d}\ell_J$ and $T=4\pi\lambda\ell_J$, this means
$R\le cT$. The initial vorticity at $\lambda X_0(0)$ is
$\frac1{4\lambda}\sum_j2\ell_j^{-1}\ge\frac1{36}\cdot\frac29=\frac1{162}$.

\emph{Navier--Stokes.} Let $0<\kappa\le\delta T_J^{-2}$. At time $T_J$ the distance of
$u^{J,\kappa}$ and $u^a$ in $L^\infty$ is at most $Ce^{-T_J/3}$ by \eqref{close}. As
$\norm{V_j^\kappa-V_j}_\infty\le C(\kappa T_J)^{1/2}\norm{\nabla V_j}_\infty$, the distance
of $u^a$ and $u^J$ is at most $C(\kappa T_J)^{1/2}\le C(\delta/T_J)^{1/2}$. So we can fix
$J>d$, depending only on $K$, such that
$|u^{J,\kappa}(x,T_J)|\ge d-\frac{13}4$ for all $x\in B(X_m,2\ell_m)$ and all
$\kappa\le\delta T_J^{-2}$. For $T\ge16\nu T_J^3/\delta$ let $\kappa=16\nu T_J/T$. The field
\[
 \tfrac14\,u^{J,\kappa}\Big(\frac{\kappa x}{4\nu},\frac{\kappa t}{16\nu}\Big)
\]
solves \eqref{ns} with viscosity $\nu$, and its initial derivatives are bounded
independently of $T$. At time $T$ its mean energy on the disc of
radius $R$ about $\frac{4\nu}\kappa X_0(T_J)$ is at least
$\frac1{16}(d-\frac{13}4)^2>K$ if $R\le2\nu\ell_m/\kappa$. As
$2\nu\ell_m/\kappa=\ell_mT/(8T_J)=cT$, this proves the theorem.
\end{proof}

\section{Scales going to zero: loss of continuity}\label{seczero}

Let $g$ be the cutoff function of Section~\ref{seceuler}. The vortices are now numbered from the largest to the smallest, and they
get new letters. For $m\ge1$ let
\begin{equation}\label{par}
 \lambda_m=9^{-m},\qquad a_m=m^{-1/2},\qquad A_m=\frac{a_m}{\lambda_m},\qquad
 \Gamma_m=\sum_{k=1}^mA_k,\qquad b_m=\lambda_m\Gamma_m ,
\end{equation}
$Z_m(y)=A_m\,g(|y|/\lambda_m)\,y^\perp$, and $\Gamma_0=0$. The field $Z_m$ is $\nabla^\perp$ of a
radial function supported in $B(0,2\lambda_m)$. Let
\begin{equation}\label{Y}
 Y_1=0,\qquad Y_{m+1}(t)=Y_m(t)+\lambda_me(\beta_m(t)),\qquad
 \beta_m(t)=m\pi+\Gamma_mt .
\end{equation}
Then $|Y_n-Y_m|\le\sum_{i\ge m}\lambda_i=\frac98\lambda_m$ for $n\ge m$. So $Y_m$ converges uniformly in time to a continuous curve
$Y_\infty$ with $|Y_\infty-Y_m|\le\frac98\lambda_m$. Put
\[
 v^J(x,t)=\sum_{m=1}^JZ_m(x-Y_m(t)),\qquad
 u(x,t)=\sum_{m=1}^\infty Z_m(x-Y_m(t))\quad\text{for }x\ne Y_\infty(t).
\]
The term with index $m$ vanishes at distance more than $\frac{25}8\lambda_m$ from $Y_\infty(t)$. So for $x\ne Y_\infty(t)$ the second sum is finite. On the curve $Y_\infty$ the sum may diverge, and
$u(t)$ is understood as an element of $L^2$. The discs
$B_m=B(Y_m,2\lambda_m)$ satisfy
\begin{equation}\label{balls}
 B_{m+1}\subset B(Y_m,\tfrac{11}9\lambda_m)\subset B(Y_m,\tfrac32\lambda_m).
\end{equation}
Hence level $m+1$ and all smaller levels lie in the rigid core of level $m$. The field
$Z_J$ is a steady solution. Lemma~\ref{nest}, applied to the levels $J-1,\ldots,1$ in this
order, shows that $v^J$ is a smooth solution. After the application at level $k$ the offset
$Y_{m+1}-Y_m$ rotates with speed $A_k+\dots+A_m$, for each $m\ge k$. For $k=1$ this is the speed
$\Gamma_m$ in \eqref{Y}.

\begin{lemma}\label{shell}
Let $S_n(t)=\sum_{k=1}^nb_ke(\beta_k(t))^\perp$ and $S_0=0$. Then
$|u(x,t)-S_{m-1}(t)|\le2b_m$ for $x\in B_m\setminus B_{m+1}$. The same bound holds for $v^J$
if $m<J$, and for $x\in B_J$ if $m=J$.
\end{lemma}
\begin{proof}
At such $x$ the levels with index larger than $m$ vanish. For $k<m$ the point lies in the core of level $k$,
where $Z_k(x-Y_k)=A_k(x-Y_k)^\perp$. Let $y=x-Y_m$. Inserting
$x-Y_k=y+\sum_{k\le i<m}\lambda_ie(\beta_i)$ and exchanging sums gives
\[
 \sum_{k<m}A_k(x-Y_k)^\perp=\Gamma_{m-1}y^\perp+\sum_{i<m}\lambda_i\Gamma_ie(\beta_i)^\perp
 =\Gamma_{m-1}y^\perp+S_{m-1}.
\]
Since $0\le g\le1$, the remainder together with $Z_m(y)$ is at most $\Gamma_m|y|\le2\lambda_m\Gamma_m$.
\end{proof}

\begin{lemma}\label{numbers}
We have $a_m\le b_m\le\frac65a_m$ and $\Gamma_{m+1}\ge6\,\Gamma_m$ for all $m$. The series
$\sum_m(-1)^mb_m$ converges.
\end{lemma}
\begin{proof}
By \eqref{par}, $b_m=\sum_{j=0}^{m-1}9^{-j}a_{m-j}$. Since $m/(m-j)\le1+j$ for $0\le j<m$, we
get
\[
 \frac{b_m}{a_m}\le\sum_{j\ge0}9^{-j}(1+j)^{1/2}\le\sum_{j\ge0}9^{-j}\Big(1+\frac j2\Big)
 =\frac{153}{128}<\frac65 .
\]
Then
\[
 \frac{\Gamma_{m+1}}{\Gamma_m}=1+\frac{9\,a_{m+1}}{b_m}
 \ge1+\frac{9}{\sqrt2}\cdot\frac56>6 .
\]
Let $s_n=\sum_{i=1}^n(-1)^ia_i$, with $s_n=0$ for $n\le0$. This is a bounded convergent
sequence, and $\sum_{m\le n}(-1)^mb_m=\sum_{j\ge0}(-1)^j9^{-j}s_{n-j}$ converges by dominated
convergence.
\end{proof}

\paragraph{A lacunary series.} The following is classical for integer frequencies \cite[Ch.~V]{Zy}. We include the proof for
real ones.
\begin{lemma}\label{lac}
Let $\Gamma_1>0$, $\Gamma_{k+1}\ge6\Gamma_k$, $\beta_k(t)=\varphi_k+\Gamma_kt$ with $\varphi_k\in\R$, and $b_k\ge0$
with $\sum b_k^2=\infty$. Then $\sup_n|\sum_{k\le n}b_ke^{i\beta_k(t)}|=\infty$ for almost
every $t\in\R$.
\end{lemma}
\begin{proof}
Otherwise there are $M<\infty$ and a bounded set $E$ of positive measure on which all partial
sums are at most $M$. Let $\widehat{1_E}(\xi)=\int_Ee^{i\xi t}\,dt$. For $n_0<n$,
\[
 4M^2|E|\ge\int_E\Big|\sum_{n_0<k\le n}b_ke^{i\beta_k}\Big|^2dt
 \ge|E|\sum_{n_0<k\le n}b_k^2
 -\sum_{\substack{n_0<j,k\le n\\j\ne k}}b_jb_k|\widehat{1_E}(\Gamma_j-\Gamma_k)| .
\]
By the Cauchy--Schwarz inequality the last sum is at most $\sum_{n_0<k\le n}b_k^2$ times
\[
 \Big(\sum_{\substack{j,k>n_0\\j\ne k}}|\widehat{1_E}(\Gamma_j-\Gamma_k)|^2\Big)^{1/2}.
\]
For $j>k$ the difference $\Gamma_j-\Gamma_k$ lies in $[\frac56\Gamma_j,\Gamma_j]$. These intervals
are disjoint for different $j$, with gaps at least $4\Gamma_1$, and for fixed $j$ the
differences are at least $5\Gamma_1$ apart. The differences with $j<k$ are the negatives of these.
So all differences are distinct and separated by a fixed distance. The function $\widehat{1_E}$ is square summable over separated sets, by the
argument of Plancherel and P\'olya. Take $\chi\in C_c^\infty(\R)$ with $\chi=1$ on the bounded
set $E$. Then $2\pi\,\widehat{1_E}=\widehat{1_E}*\widehat\chi$, so
$|\widehat{1_E}(\xi)|^2\le C\int|\widehat{1_E}(\eta)|^2|\widehat\chi(\xi-\eta)|\,d\eta$, and the sum of
$|\widehat\chi(\xi-\eta)|$ over a separated set of $\xi$ is bounded uniformly in $\eta$. The
differences with $j,k>n_0$ have absolute value at least
$\frac56\Gamma_{n_0+1}$, so the double sum tends to zero as $n_0\to\infty$. Choose $n_0$ with the
square root at most $\frac12|E|$. Then $\sum_{n_0<k\le n}b_k^2\le8M^2$ for all $n$, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cont}]
\emph{Smooth approximation.} We have $\norm{Z_m}_2\le CA_m\lambda_m^2=Ca_m\lambda_m$. So
$v^J\to u$ in $L^2$, uniformly in time. Each $v^J$ is continuous in time with values in $L^2$ and
has constant energy, and the products $v^J\otimes v^J$ converge in $L^1(\R^2)$, uniformly in time.
Hence $u$ is a weak
solution in $C([0,\infty);L^2)$ with constant energy. All supports lie in
$B(0,2\lambda_1)$.
Near a point $(x,t)$ with $x\ne Y_\infty(t)$ only finitely many terms are nonzero, because the
discs $B_m$ shrink to $Y_\infty$ uniformly in time. So $u$ is smooth there. The vorticity of
$Z_m$ is at most $CA_m$ on a disc of radius $2\lambda_m$, and
$\sum_mA_m\lambda_m^{2/q}=\sum_ma_m9^{-m(2/q-1)}<\infty$ for $q<2$.

\emph{Continuity at the initial time.} At $t=0$ we have $e(\beta_k)=(-1)^ke(0)$. By
Lemma~\ref{numbers} the vectors $S_n(0)$ converge to some $S_\infty$, and $b_m\to0$. By
Lemma~\ref{shell}, $u(x,0)\to S_\infty$ as $x\to Y_\infty(0)$. With this value at $Y_\infty(0)$ the
field $u_0$ is continuous. On $B_{J+1}$ both $u_0$ and $v^J(0)$ differ from $S_\infty$ by at most
$3b_J+\sup_{n\ge J-1}|S_n(0)-S_\infty|$, since $b_m\le\frac65a_m\le\frac65b_J$ for $m\ge J$.
Outside $B_{J+1}$ they agree. So $v^J(0)\to u_0$ uniformly.

\emph{Unboundedness.} By Lemma~\ref{numbers}, $\sum_kb_k^2\ge\sum_k\frac1k=\infty$ and $\Gamma_{k+1}\ge6\Gamma_k$. By Lemma~\ref{lac},
$\sup_n|S_n(t)|=\infty$ for almost every $t>0$. The set $B_m\setminus B_{m+1}$ contains the disc
$D_m=B(Y_m,\frac12\lambda_m)$, because $|Y_{m+1}-Y_m|=\lambda_m$ and $2\lambda_{m+1}=\frac29\lambda_m$.
These discs shrink to $Y_\infty(t)$. By Lemma~\ref{shell}, $u(t)$ is essentially unbounded in every
neighbourhood of $Y_\infty(t)$ for these $t$. By the formula in its proof with $y=0$ we have
$v^J(Y_m(t),t)=S_{m-1}(t)$ for $m\le J$. So $\norm{v^J(t)}_\infty\ge\max_{m\le J}|S_{m-1}(t)|$ tends to
infinity as $J\to\infty$ for the same $t$.
\end{proof}

\section{Remarks}

(1) For the Euler solution of Section~\ref{seceuler} the growth of the maximal speed is exactly logarithmic, by \eqref{logup}. At
time $t$ only the levels with $\ell_i\le Ct$ have turned by an angle bounded below, and
each of them contributes a bounded velocity.

(2) The mechanism changes only the phases of the vortices. For $\nu=0$ the energy of $u^J$
is constant in time, and so are the distances between consecutive centres.

(3) In Theorem~\ref{cont} the vorticity just fails to be square integrable, at every time. The discs $D_m$ are
disjoint, and $u=S_{m-1}+\Gamma_m(x-Y_m)^\perp$ on $D_m$. So the vorticity $\omega$ equals $2\Gamma_m$
there, and $\norm{\omega(t)}_2^2\ge\sum_m4\Gamma_m^2|D_m|=\pi\sum_mb_m^2=\infty$.

(4) The curve $Y_\infty(t)=\sum_m\lambda_me(\beta_m(t))$ is of Weierstrass type. The partial sums of its formal
derivative are the vectors $S_n(t)$, which are unbounded for almost every $t$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}